\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Scalars and the centre of the quasioutomorphism group},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HQ}{\mathcal Q}
\newcommand{\QQ}{\mathcal{QQ}}
\newcommand{\QOut}{\operatorname{QOut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\zinf}{\Z^{(\infty)}}

\begin{document}
\title[The centre of the quasioutomorphism group]{Scalars and the centre of the quasioutomorphism group}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 30, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the proofs, code and text under the contributor's supervision.
Anthropic's Claude found the results, wrote the proofs, the manuscript, the Lean file and the tests, and searched the literature.
The starting point was an earlier unpublished note on maps between metric models of Banach spaces, first drafted by OpenAI Codex.
OpenAI Codex reviewed and revised the manuscript, supplied the projection argument in Proposition \ref{prop:ext} and checked the references used in the revision.
The paper has not been independently refereed.}

\begin{abstract}
    Hartnick and Schweitzer call a map between groups a quasimorphism if it pulls back real quasimorphisms to real quasimorphisms.
    Modulo the natural equivalence the self-maps of this kind of a group $H$ form a ring, and its units form the group $\QOut(H)$.
    Suppose $H$ has a nonzero homogeneous quasimorphism.
    The centre of the ring consists of the real scalars whose action on homogeneous quasimorphisms is induced by a map $H\to H$.
    The centre of $\QOut(H)$ is the group of units of this scalar ring.
    This scalar ring is either $\R$ or a subring of $\Q$ containing $1$, and all these rings occur.
    If $H$ has finite first Betti number, only $\Z$ and $\R$ are possible, and $\R$ occurs exactly when the image of $H$ in a canonical Banach space is a net.
    If $H$ has an acylindrically hyperbolic quotient, for example if $H$ is a nonabelian free group, then only integers occur and the centre of $\QOut(H)$ is $\{\pm1\}$.
    In particular the classes of such self-maps of a nonabelian free group are not closed under multiplication by real numbers.
    We also give a complete separable locally convex topology on the homogeneous quasimorphisms of a finitely generated group which is invariant under $\QOut$.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{quasimorphism} on a group $G$ is a function $\varphi:G\to\R$ such that
$$
    D(\varphi)=\sup_{x,y\in G}|\varphi(xy)-\varphi(x)-\varphi(y)|
$$
is finite.
It is \emph{homogeneous} if $\varphi(x^n)=n\varphi(x)$ for all $x\in G$ and $n\in\Z$.
We write $\HQ(G)$ for the real vector space of homogeneous quasimorphisms on $G$.
Every quasimorphism $\varphi$ is at bounded distance from exactly one homogeneous quasimorphism, its \emph{homogenization} $\lim_n\varphi(x^n)/n$.
We refer to \cite{Cal2009} for background.

Hartnick and Schweitzer \cite{HaSc2016} studied maps $f:G\to H$ such that $\varphi\circ f$ is a quasimorphism for every $\varphi\in\HQ(H)$.
We call them \emph{HS-quasimorphisms}, as in \cite{LeVig2023,MiSiVi2025}.
Two of them, $f$ and $f'$, are \emph{equivalent} if $\varphi\circ f-\varphi\circ f'$ is bounded for every $\varphi\in\HQ(H)$.
Let $\QQ(G,H)$ be the set of equivalence classes.
For $f\in\QQ(G,H)$ and $\varphi\in\HQ(H)$ let $f^*\varphi$ be the homogenization of $\varphi\circ f$.
The class of $f$ is determined by the linear map $f^*:\HQ(H)\to\HQ(G)$.
Composition of maps is compatible with equivalence, and $(f\circ g)^*=g^*f^*$.
The pointwise product $x\mapsto f_1(x)f_2(x)$ induces $f_1^*+f_2^*$, so $\QQ(H,H)$ is a ring.
Its group of units is the \emph{quasioutomorphism group} $\QOut(H)$.

Hartnick and Schweitzer \cite[Theorem 4.1]{HaSc2016} state that $\QOut(H)\cong\GL_r(\R)$ if $H$ is amenable and its abelianization has finite rank $r$.
We recover this conclusion in Section~5 without using their tensor product argument.
For nonabelian free groups Hartnick and Schweitzer constructed many quasioutomorphisms and showed that the group is large.
Minasyan, Sisto and Vigolo \cite{MiSiVi2025} proved that $\operatorname{Out}(G)$ embeds in $\QOut(G)$ if $G$ is acylindrically hyperbolic without nontrivial finite normal subgroups.
In Remark 1.4 there they call groups of coarse automorphisms of nonabelian groups ``very mysterious objects, much unlike $\GL(n,\R)$''.
We show that one difference is visible in the centre.

Call $\lambda\in\R$ a \emph{scalar} of $H$ if there is a map $f:H\to H$ such that
\begin{equation}\label{eq:scalar}
    \sup_{x\in H}|\varphi(f(x))-\lambda\varphi(x)|<\infty\qquad\text{for every }\varphi\in\HQ(H).
\end{equation}
Such $f$ is an HS-quasimorphism with $f^*=\lambda$.
Let $\Lambda(H)$ be the set of scalars.
The power map $x\mapsto x^n$ shows that $\Z\subseteq\Lambda(H)$.
Products and compositions of maps show that $\Lambda(H)$ is a subring of $\R$.
We write $b_1(H)=\dim_\Q(H_{\mathrm{ab}}\otimes\Q)$, which may be infinite, and $A^\times$ for the group of units of a ring $A$.

\begin{theorem}\label{thm:main}
    Let $H$ be a group with $\HQ(H)\ne0$.
    \begin{enumerate}
        \item[(a)] The centre of the ring $\QQ(H,H)$ is $\Lambda(H)$ and the centre of $\QOut(H)$ is $\Lambda(H)^\times$.
        \item[(b)] If $b_1(H)<\infty$, then $\Lambda(H)=\Z$ or $\Lambda(H)=\R$.
        \item[(c)] If $b_1(H)=\infty$, then $\Lambda(H)\subseteq\Q$.
        Every subring of $\Q$ occurs.
        \item[(d)] If $H$ has an acylindrically hyperbolic quotient, then $\Lambda(H)=\Z$.
    \end{enumerate}
\end{theorem}

Here subrings contain $1$.
So the rings which occur are $\R$ and the subrings of $\Q$, and nothing else.
Part (d) applies to nonabelian free groups, nonelementary hyperbolic groups, mapping class groups of closed surfaces of genus at least two, and to all groups with a nonabelian free quotient.
For them the centre of $\QOut(H)$ is $\{\pm1\}$.

Our comments on \cite{HaSc2016} refer throughout to arXiv:1403.2786v1.
In \cite[\S3.1]{HaSc2016} the inclusion $\QQ(G,H)\subseteq\Hom(\HQ(H),\HQ(G))$ is said to equip $\QQ(G,H)$ with the structure of a vector space.
Sums are indeed realized by maps, and this is all that is used there for the additivity of the category.
Part (d) rules out closure under real multiples in general.
For a nonabelian free group $H$ and $\lambda\notin\Z$, the operator $\lambda I$ does not belong to the image of $\QQ(H,H)$.

The dichotomy in (b) has a geometric form.
If $b_1(H)<\infty$, then $\HQ(H)$ is the dual of a Banach space $B_H$ with dense linear span of the evaluations $F_H(x):\varphi\mapsto\varphi(x)$, see Section \ref{sec:space}.
We call a subset $A$ of a normed space $E$ a \emph{net} in $E$ if $\sup_{v\in E}\dist(v,A)<\infty$.

\begin{theorem}\label{thm:net}
    Let $H$ be a group with $b_1(H)<\infty$ and $\HQ(H)\ne0$.
    The following are equivalent.
    \begin{enumerate}
        \item[(i)] $\Lambda(H)\ne\Z$.
        \item[(ii)] $\Lambda(H)=\R$.
        \item[(iii)] $F_H(H)$ is a net in $B_H$.
        \item[(iv)] For every group $G$ with $b_1(G)<\infty$ every bounded linear operator $B_G\to B_H$ is induced by a map $G\to H$.
        \item[(v)] Every bounded linear operator $\R\to B_H$ is induced by a map $\Z\to H$.
    \end{enumerate}
\end{theorem}

Here $L:B_G\to B_H$ is \emph{induced} by $f:G\to H$ if $\sup_{x\in G}\|F_H(f(x))-LF_G(x)\|<\infty$.
Every HS-quasimorphism between groups with finite first Betti numbers induces a bounded operator by Theorem \ref{thm:op}.
So a single map inducing multiplication by $1/2$, or by any other real number which is not an integer, forces every bounded operator into $B_H$ to come from a map.
The conditions hold when $\dim\HQ(H)<\infty$, and also in some infinite-dimensional cases, see Example \ref{ex:sl}.

The proof of (i)$\Rightarrow$(iii) iterates the map.
If $f$ induces $\lambda\in(0,1)$, then the errors of its iterates form a convergent geometric series, and the numbers $m\lambda^i$ with $m\in\Z$ and $i\ge0$ are dense in $\R$.
For (d) we combine this with a quasimorphism from $H$ to $\ell^1$ with integer coordinates.
For nonabelian free groups it counts a sequence of words which do not overlap.
In general it comes from an integral version of the extension theorem of Hull and Osin \cite{HuOs2013}.

The space $B_H$ also gives a topology with the properties asked for in \cite[\S2.1]{HaSc2016}.
There the authors observe that the topology of pointwise convergence on $\HQ(H)$ is not complete, and say that it is unclear to them whether there is a complete separable locally convex topology invariant under $\operatorname{Out}(H)$.

\begin{corollary}\label{cor:top}
    Let $H$ be a countable group with $b_1(H)<\infty$, for example a finitely generated group.
    The topology of uniform convergence on norm compact subsets of $B_H$ is a complete separable Hausdorff locally convex topology on $\HQ(H)$.
    Every HS-quasimorphism $f:G\to H$ between two such groups induces a continuous map $f^*$, so $\operatorname{Out}(H)$ and $\QOut(H)$ act by homeomorphisms.
\end{corollary}

\section{The Banach space of a group}\label{sec:space}

A map $\Psi$ from a group $H$ to a Banach space $E$ is a \emph{quasimorphism} if $D(\Psi)=\sup\|\Psi(xy)-\Psi(x)-\Psi(y)\|$ is finite, and homogeneity is defined as for $\R$.
All Banach spaces are real and $E^*$ is the dual of $E$.
We start with two general facts.

\begin{lemma}\label{lem:dense}
    Let $\Psi:H\to E$ be a homogeneous quasimorphism.
    Then $\bigcup_{n\ge1}\frac1n\Psi(H)$ is dense in the closed linear span of $\Psi(H)$.
\end{lemma}

\begin{proof}
    Let $v=\sum_{i=1}^kt_i\Psi(h_i)$ and $m_i=\lfloor nt_i\rfloor$.
    For $h=h_1^{m_1}\cdots h_k^{m_k}$ the vector $\Psi(h)$ is at distance at most $(k-1)D(\Psi)$ from $\sum m_i\Psi(h_i)$.
    Hence
    $$
        \Bigl\|\frac1n\Psi(h)-v\Bigr\|\le\frac1n\Bigl((k-1)D(\Psi)+\sum_{i=1}^k\|\Psi(h_i)\|\Bigr).
    $$
    The right-hand side tends to zero.
\end{proof}

\begin{lemma}\label{lem:weak}
    Let $f_0:H\to E$ be a map such that $\beta\circ f_0$ is a quasimorphism for every $\beta\in E^*$.
    Then $f_0$ is a quasimorphism and there is exactly one homogeneous quasimorphism $\Psi:H\to E$ such that $f_0-\Psi$ is bounded.
    Moreover, $\|f_0-\Psi\|\le D(f_0)$.
\end{lemma}

\begin{proof}
    The vectors $f_0(xy)-f_0(x)-f_0(y)$ form a weakly bounded set.
    By the uniform boundedness principle it is bounded in norm, by $D=D(f_0)$ say.
    Then $\|f_0(x^{mn})-mf_0(x^n)\|\le(m-1)D$, so
    $$
        \Bigl\|\frac{f_0(x^n)}n-\frac{f_0(x^m)}m\Bigr\|\le\frac Dn+\frac Dm\qquad(m,n\ge1).
    $$
    Hence $\Psi(x)=\lim f_0(x^n)/n$ exists and $\|\Psi-f_0\|\le D$.
    Thus $\Psi$ is a quasimorphism and $\Psi(x^k)=k\Psi(x)$ for $k\ge1$.
    We have $\Psi(e)=0$, and $\Psi(x^{-1})=-\Psi(x)$ since $f_0(x^n)+f_0(x^{-n})$ is bounded.
    Two homogeneous maps at bounded distance are equal.
\end{proof}

Now let $H$ be a group with $b_1(H)<\infty$.
Choose $h_1,\dots,h_r\in H$ whose images form a basis of $H_{\mathrm{ab}}\otimes\Q$ and put
\begin{equation}\label{eq:norm}
    \|\varphi\|=\max_{i\le r}|\varphi(h_i)|+D(\varphi)\qquad(\varphi\in\HQ(H)).
\end{equation}
Here and below we take the maximum over an empty family of nonnegative numbers to be zero.

\begin{lemma}\label{lem:W}
    There is a function $W:H\to[0,\infty)$ such that $|\varphi(h)|\le W(h)\|\varphi\|$ for all $\varphi\in\HQ(H)$ and $h\in H$.
\end{lemma}

\begin{proof}
    Let $h\in H$.
    There are integers $N\ge1$ and $n_1,\dots,n_r$ such that $h^N=h_1^{n_1}\cdots h_r^{n_r}c$, where $c$ is a product of $s$ commutators.
    A homogeneous quasimorphism is invariant under conjugation, so $|\varphi([x,y])|\le D(\varphi)$ and $|\varphi(c)|\le2sD(\varphi)$.
    Hence $N|\varphi(h)|\le\sum|n_i||\varphi(h_i)|+(r+2s)D(\varphi)$.
\end{proof}

In particular \eqref{eq:norm} is a norm.
Another choice of $h_1,\dots,h_r$ gives an equivalent norm by the lemma.
For $h\in H$ let $F_H(h)\in\HQ(H)^*$ be the evaluation $\varphi\mapsto\varphi(h)$, and let $B_H$ be the closed linear span of $F_H(H)$ in $\HQ(H)^*$.

\begin{proposition}\label{prop:B}
    Let $b_1(H)<\infty$.
    \begin{enumerate}
        \item[(a)] $F_H:H\to B_H$ is a homogeneous quasimorphism with $D(F_H)\le1$.
        \item[(b)] The map which sends $\varphi\in\HQ(H)$ to the functional $b\mapsto b(\varphi)$ is an isometry of $\HQ(H)$ onto $B_H^*$.
        \item[(c)] For every homogeneous quasimorphism $\Psi$ from $H$ to a Banach space $E$ there is exactly one bounded linear operator $L:B_H\to E$ with $\Psi=LF_H$.
    \end{enumerate}
\end{proposition}

\begin{proof}
    Part (a) is clear since $D(\varphi)\le\|\varphi\|$.

    The unit ball $U$ of $\HQ(H)$ is compact for pointwise convergence.
    Indeed, it is contained in the product of the intervals $[-W(h),W(h)]$, and pointwise limits preserve homogeneity and do not increase \eqref{eq:norm}.
    Now (b) is a theorem of Dixmier and Ng \cite{Ng1971}.
    The argument is short.
    Let $V$ be the linear span of $F_H(H)$ and let $\ell$ be a linear functional on $V$ with $|\ell(v)|\le\|v\|$.
    The image of $U$ in the algebraic dual of $V$ is convex and compact for pointwise convergence on $V$.
    If it did not contain $\ell$, there would be $v\in V$ with $\ell(v)>\sup_{\varphi\in U}v(\varphi)=\|v\|$, a contradiction.
    So $\ell$ is given by an element of $U$, and $V$ is dense in $B_H$.

    For (c) let $\beta\in E^*$.
    Then $\beta\circ\Psi\in\HQ(H)$ has norm at most $M\|\beta\|$, where $M=\max\|\Psi(h_i)\|+D(\Psi)$.
    For real numbers $t_j$ and $x_j\in H$ we get
    $$
        \Bigl\|\sum t_j\Psi(x_j)\Bigr\|=\sup_{\|\beta\|\le1}\Bigl|\sum t_j\beta(\Psi(x_j))\Bigr|\le M\Bigl\|\sum t_jF_H(x_j)\Bigr\|.
    $$
    So $L$ is well defined and bounded on $V$, and it extends to $B_H$.
\end{proof}

If $b_1(H)=\infty$, there is no norm on $\HQ(H)$ for which all evaluations are bounded.
Indeed, there are $x_1,x_2,\dots$ in $H$ at which homomorphisms $H\to\R$ take arbitrary prescribed values.

\begin{theorem}\label{thm:op}
    Let $b_1(G),b_1(H)<\infty$ and let $f:G\to H$ be a map.
    The following are equivalent.
    \begin{enumerate}
        \item[(i)] $f$ is an HS-quasimorphism.
        \item[(ii)] $\sup_{x,y\in G}\|F_H(f(xy))-F_H(f(x))-F_H(f(y))\|<\infty$.
        \item[(iii)] $f$ induces a bounded linear operator $L_f:B_G\to B_H$.
    \end{enumerate}
    In this case $L_f$ is unique, $f^*$ is its adjoint, and $L_f$ depends only on the class of $f$.
    This gives an injective additive map $\QQ(G,H)\to\mathcal L(B_G,B_H)$ compatible with composition.
\end{theorem}

\begin{proof}
    Suppose (i).
    Since $B_H^*=\HQ(H)$, Lemma \ref{lem:weak} applies to $f_0=F_H\circ f$.
    It gives (ii) and a homogeneous quasimorphism $\Psi:G\to B_H$ at bounded distance from $F_H\circ f$.
    By Proposition \ref{prop:B}(c) we have $\Psi=L_fF_G$, which is (iii).
    Condition (ii) implies (i) by composing with elements of $B_H^*$, and (iii) implies (ii).
    For $\varphi\in B_H^*$ the map $\varphi\circ f=\varphi\circ F_H\circ f$ is at bounded distance from $\varphi\circ L_f\circ F_G$, so $f^*\varphi=\varphi\circ L_f$.
    The remaining statements follow.
\end{proof}

So the condition of Hartnick and Schweitzer, which concerns each $\varphi$ separately, holds uniformly on the unit ball of $\HQ(H)$.
Leitner and Vigolo \cite[\S12.3]{LeVig2023} consider the largest coarse structure $\mathcal E_{H\to\R}$ on $H$ for which all quasimorphisms $H\to\R$ are controlled, and ask to understand it for specific groups.
A set $S\subseteq H\times H$ belongs to it if and only if $\varphi(x)-\varphi(y)$ is bounded on $S$ for each $\varphi\in\HQ(H)$.
By the uniform boundedness principle this means that $\|F_H(x)-F_H(y)\|$ is bounded on $S$.
So for $b_1(H)<\infty$ this coarse structure comes from the single pseudometric $\|F_H(x)-F_H(y)\|$.
By \cite[Proposition 4.9]{MiSiVi2025} the group of its coarse automorphisms is $\QOut(H)$.
On $[H,H]$ closely related metrics were studied in \cite{KaKiMaMaMi2023}.

\begin{proof}[Proof of Corollary \ref{cor:top}]
    The topology is locally convex and Hausdorff.
    A Cauchy net in it converges, uniformly on compact sets, to a linear functional on $B_H$ which is continuous on every compact set.
    A convergent sequence together with its limit is compact, so this functional is continuous and the topology is complete.
    Since $H$ is countable, $B_H$ is separable.
    Hence every ball of $B_H^*$ is compact and metrizable in the weak$^*$ topology, which coincides on it with the topology of uniform convergence on compact sets.
    So $\HQ(H)$ is a countable union of separable sets.
    Finally $f^*$ is the adjoint of $L_f$, and $L_f$ maps compact sets to compact sets.
\end{proof}

\section{Scalars and nets}

The next theorem does not require a finite Betti number.

\begin{theorem}\label{thm:iter}
    Let $H$ be a group with $\Lambda(H)\ne\Z$ and let $\Psi:H\to E$ be a homogeneous quasimorphism with values in a Banach space.
    Then $\Psi(H)$ is a net in the closed linear span $E_0$ of $\Psi(H)$.
    More precisely, if $0<\lambda<1$ and $\|\Psi(f(x))-\lambda\Psi(x)\|\le K$ for all $x\in H$, then $\dist(v,\Psi(H))\le K/(1-\lambda)$ for all $v\in E_0$.
\end{theorem}

\begin{proof}
    Let $\lambda\in\Lambda(H)\setminus\Z$.
    Since $\Lambda(H)$ is a ring containing $\Z$, we may replace $\lambda$ by $\lambda-\lfloor\lambda\rfloor$ and assume $0<\lambda<1$.
    Take $f$ as in \eqref{eq:scalar}.
    For every $\beta\in E^*$ we have $\beta\circ\Psi\in\HQ(H)$, so $\beta(\Psi(f(x))-\lambda\Psi(x))$ is bounded in $x$.
    By the uniform boundedness principle there is $K$ as in the second statement.

    For the iterates $f^i$ we get
    $$
        \|\Psi(f^i(x))-\lambda^i\Psi(x)\|\le K(1+\lambda+\dots+\lambda^{i-1})\le\frac K{1-\lambda}\qquad(x\in H,\ i\ge0).
    $$
    Let $v\in E_0$ and $\varepsilon>0$.
    By Lemma \ref{lem:dense} there are $h\in H$ and $n\ge1$ with $\|v-\frac1n\Psi(h)\|<\varepsilon$.
    Choose $i$ such that $\lambda^i\|\Psi(h)\|<\varepsilon$ and let $m=\lfloor1/(n\lambda^i)\rfloor$.
    Then $|m\lambda^i-\frac1n|\le\lambda^i$.
    For $g=f^i(h^m)$ the vector $\Psi(g)$ is at distance at most $K/(1-\lambda)$ from $\lambda^i\Psi(h^m)=m\lambda^i\Psi(h)$, which is at distance less than $\varepsilon$ from $\frac1n\Psi(h)$.
    Hence $\|v-\Psi(g)\|<K/(1-\lambda)+2\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:net}]
    Theorem \ref{thm:iter} with $\Psi=F_H$ gives (i)$\Rightarrow$(iii).

    Suppose (iii) and let $r>\sup_v\dist(v,F_H(H))$.
    For a bounded operator $L:B_G\to B_H$ choose $f(x)\in H$ with $\|F_H(f(x))-LF_G(x)\|<r$ for every $x\in G$.
    This $f$ induces $L$, so (iv) holds.
    Taking $G=H$ and $L=\lambda$ gives (ii), and (ii) implies (i).
    For $G=\Z$ we have $B_\Z=\R$ and $F_\Z(n)=n$ up to scaling, so (iv) implies (v).

    Suppose (v) and put $A=F_H(H)$.
    For every $v\in B_H$ there is a positive integer $k$ such that $\dist(nv,A)\le k$ for all $n\in\Z$.
    The sets of all $v$ with this property for a given $k$ are closed.
    By Baire's theorem there are $k$, $v_0\in B_H$ and $\rho>0$ such that $\dist(nw,A)\le k$ whenever $\|w-v_0\|\le\rho$ and $n\in\Z$.
    Let $v\in B_H$ and choose a positive integer $n\ge\|v\|/\rho$.
    Then $nv_0+v=n(v_0+v/n)$ and $nv_0$ are at distance at most $k$ from $A$.
    Since $F_H(xy^{-1})$ is within $D(F_H)\le1$ of $F_H(x)-F_H(y)$, we get $\dist(v,A)\le2k+1$.
    This is (iii).
\end{proof}

Theorem \ref{thm:main}(b) follows.
We turn to infinite Betti numbers.

\begin{proof}[Proof of Theorem \ref{thm:main}(c)]
    Let $V=H_{\mathrm{ab}}\otimes\Q$, let $\pi:H\to V$ be the natural homomorphism, and regard $V$ as a subset of $V_\R=V\otimes_\Q\R$.
    Let $\lambda\in\Lambda(H)$ and let $f$ be as in \eqref{eq:scalar}.
    Since $\pi(H)$ spans $V$, there are $x_1,x_2,\dots$ in $H$ such that the vectors $\pi(x_j)$ are linearly independent over $\Q$.
    Put
    $$
        d_j=\pi(f(x_j))-\lambda\pi(x_j)\in V_\R.
    $$
    For every linear functional $a:V_\R\to\R$ the homomorphism $a\circ\pi$ belongs to $\HQ(H)$, so the sequence $a(d_j)$ is bounded.
    If the vectors $d_j$ spanned an infinite-dimensional space, some subsequence would be linearly independent and we could choose $a$ unbounded on it.
    So all $d_j$ lie in $W\otimes_\Q\R$ for a finite-dimensional rational subspace $W$ of $V$.

    Choose $j$ with $\pi(x_j)\notin W$ and a linear functional $b:V\to\Q$ which vanishes on $W$ and satisfies $b(\pi(x_j))=1$.
    Its extension to $V_\R$ vanishes at $d_j$, so
    \begin{equation}\label{eq:rational}
        \lambda=b(\pi(f(x_j)))\in\Q.
    \end{equation}

    Let $A$ be a subring of $\Q$ and let $H$ be the additive group $A^{(\infty)}$ of finitely supported sequences in $A$.
    A homogeneous quasimorphism on an abelian group is a homomorphism, and a homomorphism from $H$ to $\R$ is the restriction of a $\Q$-linear map $\Q^{(\infty)}\to\R$.
    So multiplication by $a\in A$ on $H$ induces the scalar $a$, and $A\subseteq\Lambda(H)$.
    Conversely, let $\lambda\in\Lambda(H)$ and let $x_j$ be the $j$th unit vector.
    The space $W$ above is contained in $\Q^m$ for some $m$, and for $j>m$ we may take for $b$ the $j$th coordinate.
    Then \eqref{eq:rational} says that $\lambda$ is a coordinate of $f(x_j)$, so $\lambda\in A$.
\end{proof}

Finally we identify the centres.
For $\varphi\in\HQ(H)$ and $h\in H$ consider the map
$$
    e_{\varphi,h}:H\to H,\qquad e_{\varphi,h}(x)=h^{\lfloor\varphi(x)\rfloor}.
$$
For every $\psi\in\HQ(H)$ we have
$$
    \psi(e_{\varphi,h}(x))=\lfloor\varphi(x)\rfloor\,\psi(h).
$$
So $e_{\varphi,h}$ is an HS-quasimorphism and
\begin{equation}\label{eq:rank}
    e_{\varphi,h}^*\psi=\psi(h)\varphi.
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:main}(a)]
    Elements of $\Lambda(H)$ are central in $\QQ(H,H)$.
    Let $T=f^*$ commute with all maps \eqref{eq:rank}.
    Then
    \begin{equation}\label{eq:central}
        \psi(h)\,T\varphi=(T\psi)(h)\,\varphi\qquad(\varphi,\psi\in\HQ(H),\ h\in H).
    \end{equation}
    Fix $\psi$ and $h$ with $\psi(h)=1$ and put $\lambda=(T\psi)(h)$.
    We get $T\varphi=\lambda\varphi$ for all $\varphi$, so $\lambda\in\Lambda(H)$.
    This gives the centre of the ring.

    Let $T$ be central in $\QOut(H)$.
    For $\varphi\in\HQ(H)$, $h\in H$ and $t\in\R$ with $1+t\varphi(h)\ne0$ the element $u=1+e_{t\varphi,h}$ of $\QQ(H,H)$ acts on $\HQ(H)$ by $\psi\mapsto\psi+t\psi(h)\varphi$.
    It is invertible, and its inverse is $1+e_{s\varphi,h}$ with $s=-t/(1+t\varphi(h))$.
    So $T$ commutes with $u$ and therefore with $e_{t\varphi,h}$.
    Choosing $t\ne0$ we obtain \eqref{eq:central}, and $T=\lambda\in\Lambda(H)$.
    The same holds for $T^{-1}$.
    Conversely, the classes inducing $\lambda I$ and $\lambda^{-1}I$ for $\lambda\in\Lambda(H)^\times$ are inverse by faithfulness of pullback, and both are central.
\end{proof}

An isomorphism in the category of Hartnick and Schweitzer preserves the scalar ring, since its pullback intertwines scalar operators.
This gives a counterexample to \cite[Lemma 4.3]{HaSc2016} even in rank one.
Take $H=\Z$ and regard $H\otimes_\Z\R=\R$ as a discrete group.
Rounding $n\mapsto\lfloor\lambda n\rfloor$ gives $\Lambda(\Z)=\R$.
In contrast, $\Lambda(\R)=\Q$ by Theorem \ref{thm:main}(c), since $\R$ has infinite rational rank and multiplication by any rational number acts as that scalar on all additive functions.
In particular, the natural inclusion cannot be invertible.
Indeed, its pullback kills any nonzero $\Q$-linear functional on $\R$ that vanishes at $1$, and such functionals exist by extending $\{1,\sqrt2\}$ to a Hamel basis.

\begin{remark}\label{rem:fin}
    If $\dim\HQ(G)<\infty$, then $\QQ(G,H)$ is a real vector space for every group $H$.
    Indeed, choose $g_1,\dots,g_k\in G$ and a basis $\varphi_1,\dots,\varphi_k$ of $\HQ(G)$ with $\varphi_i(g_j)=\delta_{ij}$.
    If $f\in\QQ(G,H)$, then $f^*\psi=\sum_i(f^*\psi)(g_i)\varphi_i$, and $\psi(f(g_i^m))$ is at bounded distance from $m(f^*\psi)(g_i)$ for $m\in\Z$.
    So for $\lambda\in\R$ the map $x\mapsto\prod_if(g_i^{\lfloor\lambda\varphi_i(x)\rfloor})$ induces $\lambda f^*$.
\end{remark}

\section{Integral quasimorphisms}

Let $\zinf$ be the group of finitely supported sequences of integers with the $\ell^1$ norm.
A quasimorphism $c:H\to\zinf$ is a map with $C=\sup\|c(xy)-c(x)-c(y)\|_1<\infty$.
We write $c_j$ for its coordinates.

\begin{theorem}\label{thm:int}
    If there is a quasimorphism $c:H\to\zinf$ with infinitely many unbounded coordinates, then $\Lambda(H)=\Z$.
\end{theorem}

\begin{proof}
    Let $\Psi:H\to\ell^1$ be the homogenization of $c$ from Lemma \ref{lem:weak}, so that $\|\Psi-c\|_1\le C$.
    Suppose that $\Lambda(H)\ne\Z$.
    By Theorem \ref{thm:iter} there is $r$ such that every $v$ in the closed span of $\Psi(H)$ is at distance less than $r$ from $\Psi(H)$, hence at distance less than $r+C$ from $\zinf$.
    Let $h\in H$ and let $J$ be a finite set of indices $j$ with $\Psi_j(h)\ne0$.
    Applying this to $v=t\Psi(h)$ we get
    $$
        \sum_{j\in J}\dist(t\Psi_j(h),\Z)<r+C\qquad(t\in\R).
    $$
    The mean value of $\dist(ta,\Z)$ over $t\in[0,T]$ tends to $1/4$ as $T\to\infty$ for every $a\ne0$.
    Hence $|J|\le4(r+C)$.
    So $\Psi(h)$ has at most $4(r+C)$ nonzero coordinates, for every $h\in H$.

    On the other hand, $\Psi_j\ne0$ whenever $c_j$ is unbounded.
    Let $J$ be a set of $m$ such indices and for $j\in J$ choose $h_j\in H$ with $\Psi_j(h_j)\ne0$.
    None of the linear forms $n\mapsto\sum_{i\in J}n_i\Psi_j(h_i)$ with $j\in J$ vanishes identically on $\R^J$.
    So there is $n\in\Z^J$ at which none of them is zero.
    For the product $g_k$ of the elements $h_i^{kn_i}$ over $i\in J$, in any fixed order, the vector $\Psi(g_k)$ is within $(m-1)D(\Psi)$ of $k\sum_in_i\Psi(h_i)$.
    Thus for large $k$ all coordinates $\Psi_j(g_k)$ with $j\in J$ are nonzero.
    For $m>4(r+C)$ this is a contradiction.
\end{proof}

We now find such quasimorphisms.
Counting functions on free groups go back to Brooks \cite{Br1981}, and families of words without overlaps are used in \cite[\S2]{HaSc2016} and in many earlier papers.
We need that all the words are counted simultaneously with a bounded total error.

\begin{proposition}\label{prop:free}
    Let $F$ be free with a basis containing $a\ne b$ and let $w_j=a^2(ba)^jb^2$ for $j\ge1$.
    For a reduced word $x$ let $c_j(x)$ be the number of its subwords equal to $w_j$ minus the number of its subwords equal to $w_j^{-1}$.
    Then $c=(c_j)_{j\ge1}:F\to\zinf$ satisfies $c(x^{-1})=-c(x)$,
    $$
        \|c(xy)-c(x)-c(y)\|_1\le3\qquad(x,y\in F),
    $$
    and $c_j(w_j^k)=k$ for $k\ge1$.
\end{proposition}

\begin{proof}
    We claim that two different occurrences of words from $\{w_j^{\pm1}:j\ge1\}$ in a reduced word have no letter in common.
    This is clear for an occurrence of $w_i$ and an occurrence of $w_j^{-1}$, since the first word contains only the letters $a,b$ and the second only $a^{-1},b^{-1}$.
    By taking inverses it is enough to consider $w_i$ and $w_j$.
    The word $a^2$ occurs in $w_j$ only at the beginning and $b^2$ only at the end.
    Suppose that the two occurrences have a common letter and that $w_i$ begins earlier than $w_j$.
    Then the first letter $a$ of $w_j$ lies in $w_i$ and is not the last letter $b$ of $w_i$.
    So $a^2$ occurs in $w_i$ away from the beginning, which is impossible.
    If both occurrences begin at the same place, then one of the words is an initial segment of the other and ends with $b^2$, so the words are equal and the occurrences coincide.

    By the claim at most one occurrence crosses a given point between two letters of a reduced word.
    Write $x=uz$ and $y=z^{-1}v$, where the products $uz$, $z^{-1}v$ and $uv$ are reduced.
    Then $c(x)-c(u)-c(z)$, $c(y)-c(z^{-1})-c(v)$ and $c(xy)-c(u)-c(v)$ have norm at most $1$.
    Since $c(z^{-1})=-c(z)$, the bound follows.
    In $w_j^k$ the word $a^2$ occurs only at the beginnings of the $k$ factors, so $c_j(w_j^k)=k$.
\end{proof}

For acylindrically hyperbolic groups we use the following result.
We refer to \cite{DaGuOs2017,Os2016} for the definition of a hyperbolically embedded subgroup.

\begin{proposition}\label{prop:ext}
    Let $P$ be a hyperbolically embedded subgroup of a group $G$ and let $q:P\to\zinf$ be a quasimorphism with $q(x^{-1})=-q(x)$.
    There is a quasimorphism $Q:G\to\zinf$ with $Q|_P=q$.
\end{proposition}

Without the integrality of $Q$ this is a case of a theorem of Hull and Osin \cite[Theorem 1.4]{HuOs2013}.
We adapt their construction in \cite[\S\S3--4]{HuOs2013}.
We use sets of nearest points and an antisymmetric choice in place of averaging.
We give the cancellation argument explicitly since it requires equality of entire sets.

\begin{proof}
    Fix a relative Cayley graph as in \cite[Definition 2.1]{HuOs2013}, with graph metric $d$.
    A path \emph{crosses} a left coset $U$ of $P$ if it uses an edge in $U$ labelled by the copy of $P\setminus\{e\}$ in the relative alphabet.
    On $U$ write $\widehat d$ for the distance obtained by forbidding these edges in $U$ alone.
    It may be infinite, but its balls of finite radius are finite.
    We use the isolated component bound \cite[Lemma 2.4]{HuOs2013}.
    There is a constant $C>0$ such that if $a,b\in U$ are joined by at most four geodesic pieces without crossing $U$, then $\widehat d(a,b)\le5C$.
    Indeed, for $a\ne b$ close the path by a $P$-edge in $U$, which is isolated in the resulting polygon.

    Write $\pi_U(f)$ for the nonempty set of points of $U$ nearest to $f$ in $d$.
    Two points in $\pi_U(f)$ can be joined through $f$ by two shortest paths to $U$, neither of which crosses $U$.
    Thus $\pi_U(f)$ has $\widehat d$-diameter at most $5C$ and is finite.
    Put $U\in S(f,g)$ if either $f,g\in U$ are distinct or
    $$
        \widehat d(a,b)>5C\quad\text{for some }a\in\pi_U(f),\ b\in\pi_U(g).
    $$
    In the latter case every path from $f$ to $g$ consisting of at most two geodesic pieces crosses $U$.
    Otherwise adding shortest paths from $a$ to $f$ and from $g$ to $b$ contradicts the bound above.
    Thus $S(f,g)$ is finite, $S(f,f)=\emptyset$, and $S(f,g)=\{U\}$ for distinct $f,g\in U$, by taking the single $P$-edge.

    Let $D$ be the defect of $q$ and $K=\max\{\|q(p)\|_1:p\in P,\ \widehat d(e,p)\le5C\}$.
    For every coset $U$ put
    $$
        V_U(f,g)=\{q(a^{-1}b):a\in\pi_U(f),\ b\in\pi_U(g)\}.
    $$
    Its diameter is at most $2D+2K$, by writing $a^{-1}b=(a^{-1}a')(a'^{-1}b')(b'^{-1}b)$ for another pair $a',b'$.
    On finite nonempty subsets of $\zinf$ choose $\sigma$ with $\sigma(-V)=-\sigma(V)$.
    Take zero if $V=-V$, and otherwise choose an element of one set in each pair $\{V,-V\}$ and its negative for the other.
    Let $R_U(f,g)=\sigma(V_U(f,g))$ for $U\in S(f,g)$ and zero otherwise.
    For all $a\in\pi_U(f)$ and $b\in\pi_U(g)$ we have
    \begin{equation}\label{eq:close}
        \|R_U(f,g)-q(a^{-1}b)\|_1\le 2D+2K.
    \end{equation}
    Indeed, outside $S(f,g)$ all values have norm at most $K$.
    Inside, use the diameter bound, noting that in a symmetric set it bounds the distance from each value to its negative.

    Fix $f,g,h\in G$ and put
    $$
        T_U=R_U(f,g)+R_U(g,h)+R_U(h,f).
    $$
    Choose $a\in\pi_U(f)$, $b\in\pi_U(g)$ and $z\in\pi_U(h)$, using the same point on the two sides at each vertex.
    By \eqref{eq:close} and antisymmetry,
    $$
        \|T_U\|_1\le 3(2D+2K)+
        \|q(a^{-1}b)+q(b^{-1}z)-q(a^{-1}z)\|_1\le7D+6K.
    $$

    \emph{Cancellation.}
    We show that $T_U=0$ for all but at most two $U\in S(f,g)$.
    Assume $|S(f,g)|>2$.
    Then $f,g$ lie in different cosets, so every path from $f$ to $g$ made of at most two geodesic pieces crosses all the cosets in $S(f,g)$.
    A geodesic crossing $U$ does so only once and enters it after exactly $d(f,U)$ steps if it starts at $f$, since $U$ has diameter at most one.
    Thus the order of the crossings is fixed on all geodesics from $f$ to $g$.
    Assign each coset to $f$ or $g$ so that every geodesic from the assigned endpoint to $h$ crosses it.
    This is possible since otherwise two geodesics through $h$ would avoid crossing it.

    Suppose $U$ is assigned to $f$ and a later coset $W$ is also assigned to $f$.
    We claim that
    \begin{equation}\label{eq:nearest}
        \pi_U(g)=\pi_U(h)=\{u\in U:d(u,W)=d(U,W)\}.
    \end{equation}
    Indeed, $d(f,W)=d(f,U)+1+d(U,W)$ by following a geodesic to $g$ up to $W$ for one inequality and using the diameter of $U$ for the other.
    For $t=g,h$ every geodesic from $f$ to $t$ crosses $W$, so
    $$
        \begin{aligned}
            d(f,t)&=d(f,W)+1+d(W,t)\\
            &\le d(f,U)+1+d(U,t)\\
            &\le d(f,U)+1+d(U,W)+1+d(W,t)=d(f,t).
        \end{aligned}
    $$
    Hence $d(U,t)=d(U,W)+1+d(W,t)$, so every point on the right of \eqref{eq:nearest} is nearest to $t$ in $U$.
    Conversely, for $u\in\pi_U(t)$ go from $f$ to a nearest point of $U$, then to $u$ in at most one step and then to $t$ by a shortest path.
    Equality above forces this path to be geodesic and the middle step to have length one.
    It crosses $W$ after $u$, since $d(f,W)>d(f,U)$.
    Thus $d(U,t)\ge d(u,W)+1+d(W,t)$, proving \eqref{eq:nearest}.

    Since $g,h\notin U$, the equality of the two projections in \eqref{eq:nearest} gives $U\in S(f,h)$, while their common $\widehat d$-diameter is at most $5C$, so $U\notin S(g,h)$.
    As $V_U(f,g)=V_U(f,h)$ and $R_U$ is antisymmetric, $T_U=0$.
    Reversing the order gives the same conclusion for cosets assigned to $g$, leaving at most one exception for each endpoint.
    Applying this to all three sides leaves at most six nonzero terms in total.

    Put $R(f,g)=\sum_U R_U(f,g)$, a finite sum in $\zinf$.
    Left translation preserves both metrics, so for $k\in G$ we have
    $$
        \pi_{kU}(kf)=k\pi_U(f),\qquad S(kf,kg)=kS(f,g),\qquad
        V_{kU}(kf,kg)=V_U(f,g).
    $$
    In the last equality we used $(ka)^{-1}(kb)=a^{-1}b$.
    Since the same function $\sigma$ is used for all cosets, $R(kf,kg)=R(f,g)$.
    For $Q(g)=R(e,g)$ we get
    $$
        \|Q(g)+Q(h)-Q(gh)\|_1
        =\|R(e,g)+R(g,gh)+R(gh,e)\|_1\le6(7D+6K).
    $$
    For $g\in P\setminus\{e\}$ only $P$ contributes and $V_P(e,g)=\{q(g)\}$, so $Q(g)=q(g)$.
    Also $Q(e)=0=q(e)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}(d)]
    A quasimorphism on a quotient of $H$ with infinitely many unbounded coordinates can be composed with the quotient map.
    So by Theorem \ref{thm:int} it is enough to find one on an acylindrically hyperbolic group $G$.
    By \cite[Theorem 1.2]{Os2016} and \cite[Theorem 2.24]{DaGuOs2017} the group $G$ has a hyperbolically embedded subgroup $P\cong F\times K$, where $F$ is free of rank two and $K$ is finite.
    Let $q(x,k)=c(x)$ for $x\in F$ and $k\in K$, where $c$ is taken from Proposition \ref{prop:free}.
    The extension $Q$ from Proposition \ref{prop:ext} has infinitely many unbounded coordinates.
\end{proof}

For groups with a nonabelian free quotient Proposition \ref{prop:free} and Theorem \ref{thm:int} suffice.

\section{An example and a question}

If $\dim\HQ(H)<\infty$, then $\Lambda(H)=\R$ whenever $\HQ(H)\ne0$.
Indeed, $b_1(H)<\infty$, and if $F_H(h_1),\dots,F_H(h_k)$ is a basis of $B_H$, then the vectors $F_H(h_1^{n_1}\cdots h_k^{n_k})$ form a net.
Thus Theorems \ref{thm:net} and \ref{thm:op} give $\QOut(H)\cong\GL(B_H)$.
For amenable $H$, homogeneous quasimorphisms are homomorphisms, so $\dim\HQ(H)=b_1(H)$.
This recovers the finite-rank formula for $\QOut(H)$ in \cite[Theorem 4.1]{HaSc2016}, including the trivial group of units when $\HQ(H)=0$.
A similar statement for the coarse structure of $[H,H]$ is \cite[Proposition 1.1]{KaKiMaMaMi2023}.
The next example shows that $\Lambda(H)=\R$ is also possible for infinite-dimensional $\HQ(H)$.

\begin{example}\label{ex:sl}
    Let $S$ be the universal covering group of $\operatorname{SL}_2(\R)$ regarded as a discrete group, and let $\rho:S\to\R$ be the translation number, normalized by $\rho(z)=1$ for a generator $z$ of the centre $Z$ of $S$.
    It is a homogeneous quasimorphism, see \cite[\S2.3.3]{Cal2009}, and it is onto because the one-parameter subgroup covering the rotations acts by translations on the universal covering of the projective line.

    We have $\HQ(S)=\R\rho$.
    Indeed, let $\varphi\in\HQ(S)$ and $\varphi'=\varphi-\varphi(z)\rho$.
    Homogeneous quasimorphisms are additive on commuting elements, so $\varphi'$ is constant on cosets of $Z$ and descends to a homogeneous quasimorphism on $\operatorname{PSL}_2(\R)$.
    A unipotent element $u$ is conjugate to $u^4$ there, so $\varphi'(u)=0$.
    Write $U(t)$ and $L(t)$ for the upper and lower elementary unipotent matrices with off-diagonal entry $t$.
    A matrix with entries $a,b,c,d$ in row order and $c\ne0$ equals $U((a-1)/c)L(c)U((d-1)/c)$.
    When $c=0$, left multiplication by $L(1)$ reduces to the preceding case.
    Thus four factors suffice, so $\varphi'$ is bounded and hence zero.
    Each elementary one-parameter subgroup lifts from the identity, and conjugation by a suitable diagonal element takes each such lift to its fourth power.
    Hence $\rho$ vanishes on these lifts.
    The product of the lifts of $U(1),L(-1),U(1)$ projects to a quarter turn in $\operatorname{SL}_2(\R)$, whose action on the projective line has rotation number $1/2$ modulo $\Z$.
    Its translation number is therefore nonzero, so $D(\rho)>0$.

    Let $H=\bigoplus_{i\ge1}S$ and $h=(h_i)\in H$.
    The coordinates commute, so every $\varphi\in\HQ(H)$ has the form $\varphi(h)=\sum_ia_i\rho(h_i)$.
    By choosing the arguments in each coordinate separately we see that $D(\varphi)=D(\rho)\sum|a_i|$.
    Hence $\HQ(H)=\ell^1$, there are no nonzero homomorphisms $H\to\R$, and $B_H$ is $c_0$ with a multiple of its norm, where $F_H(h)=(\rho(h_i))_i$.
    The image consists of all finitely supported real sequences.
    It is dense and therefore a net, so $\Lambda(H)=\R$ and every bounded operator on $c_0$ is induced by a map $H\to H$.
    For a countable example take the inverse image of $\operatorname{PSL}_2(\R\cap\overline{\Q})$ in $S$ and form the same direct sum.
    This subgroup contains $Z$, and the factorization and conjugations above use only algebraic entries when the original matrix has algebraic entries.
    The argument still gives $\HQ(H)=\ell^1$ and $B_H=c_0$ up to scaling.
    Lifts of rotations through rational multiples of $\pi$ realize every rational translation number.
    Thus the image contains all finitely supported rational sequences and is countable and dense in $c_0$.
    The net and operator conclusions follow as before.
\end{example}

\begin{question}
    Is there a finitely generated group $H$ with $\Lambda(H)=\R$ and $\dim\HQ(H)=\infty$?
\end{question}

By Theorem \ref{thm:main}(d) such a group has no acylindrically hyperbolic quotient.
By Theorem \ref{thm:net} its image would be a net in the infinite-dimensional space $B_H$, and $\QOut(H)$ would be the group of all invertible bounded operators on $B_H$.

The Lean file verifies Lemma \ref{lem:dense} and the quantitative part of Theorem \ref{thm:iter} assuming a uniform vector norm bound $K$.
It also verifies the reduction to the fractional part, the realization of all scalars under this bound for a nonintegral scalar, and the linear algebra deduction from \eqref{eq:central}.
The uniform boundedness argument, the construction of the units giving \eqref{eq:central} and the extension in Proposition \ref{prop:ext} are outside the formalization.

\end{document}